\documentclass[11pt,reqno]{amsart}
\usepackage{iftex}
\iftutex
  \usepackage{lmodern}
  \usepackage{unicode-math}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
  \input{glyphtounicode}\pdfgentounicode=1
  \pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=-1
\fi
\usepackage{array,booktabs,url}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}

\makeatletter
\def\@textbottom{\vskip\z@\@plus.5\linespacing}

\def\section{\@startsection{section}{1}%
  \z@{1.5\linespacing\@plus.5\linespacing}{.75\linespacing}%
  {\normalfont\scshape\centering}}
\def\subsection{\@startsection{subsection}{2}%
  \z@{\linespacing\@plus.5\linespacing}{-.5em}%
  {\normalfont\bfseries}}
\def\thm@space@setup{%
  \thm@preskip=.7\baselineskip\@plus.2\baselineskip\@minus.2\baselineskip
  \thm@postskip=\thm@preskip}

\newcommand{\proofstep}[1]{\par
  \addvspace{.5\linespacing\@plus.7\linespacing}%
  \noindent{\normalfont\bfseries #1.}\hskip5\p@\@plus\p@\@minus\p@
  \ignorespaces}

\AtBeginDocument{\let\house@label\label \def\label#1#{\house@labeli{#1}}}
\def\house@labeli#1#2{\house@label#1{#2}\ifvmode\nobreak\fi}

\let\house@makecol\@makecol
\def\@makecol{\ifvoid\footins\else
  \dimen@\dp\@cclv \setbox\@cclv\vbox{\unvbox\@cclv\kern-\dimen@}\fi
  \house@makecol}

\let\house@mmeasure\mmeasure@
\def\mmeasure@#1{\house@mmeasure{#1}\global\dt@ptrue}

\AtBeginDocument{\let\glb@currsize\relax}

\def\@cite#1#2{{\@citestyle[\citeform{#1}\if@tempswa,~#2\fi]}}

\def\@settitle{\begin{center}\baselineskip14\p@\relax
  \bfseries\@title\end{center}}
\let\house@maketitle\maketitle
\def\maketitle{\edef\shorttitle{\expandafter\expandafter\expandafter
  \unexpanded\expandafter\expandafter\expandafter{\shorttitle}}%
  \house@maketitle}
\makeatother

\allowdisplaybreaks

\newcommand{\PaperTitle}{Approximate Duality from the Entropy of Linear Combinations}
\newcommand{\ShortPaperTitle}{Approximate duality from linear combinations}

\newcommand{\PaperAuthor}{Benedek Blackthorn}
\newcommand{\PaperEmpty}{}
\newcommand{\PaperDOI}{10.5281/zenodo.25267421}
\newcommand{\PaperORCID}{0009-0004-3906-2919}
\newcommand{\ReleaseVersion}{1.0.0}
\newcommand{\PaperAuthorNote}{Independent researcher.
  ORCID \href{https://orcid.org/\PaperORCID}{\PaperORCID}.
  Version \ReleaseVersion.
  \ifx\PaperDOI\PaperEmpty\else DOI \href{https://doi.org/\PaperDOI}{\PaperDOI}.\fi}
\newcommand{\PaperDate}{December 16, 2026}
\newcommand{\PaperKeywords}{approximate duality, collision entropy, matching vector families, finite abelian groups}

\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},pdfsubject={Version \ReleaseVersion, DOI \PaperDOI},pdfkeywords={\PaperKeywords},pdflang={en}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\KL}{D_{\rm KL}}
\newcommand{\size}[1]{\ell(#1)}
\newcommand{\Gd}{\widehat G}
\newcommand{\Law}{\mathcal L}

\title[\ShortPaperTitle]{\PaperTitle}
\author{\PaperAuthor}
\thanks{\PaperAuthorNote}
\date{\PaperDate}
\begin{document}

\begin{abstract}
We prove the approximate duality conjecture of Ben-Sasson and Ron-Zewi.
Suppose two independent binary vectors in dimension $n$ have inner
product bias at least $2^{-h}$, $0\le h\le n$. We can make their inner
product constant by restricting each vector to an affine subspace of
probability at least $2^{-C\sqrt{nh}}$. The loss in bits is sharp up to
an absolute factor. For the character pairing on a finite abelian
group $G$ of exponent $q\ge2$, the same bound holds for cosets with
$n=\log_2|G|$ and $q^C$ replacing $C$.
Every matching vector family modulo $m$ in dimension $d$ has size at
most $2^{m^C\sqrt d}$ for an absolute $C$. An integer lift of the binary
inner product that agrees with a row offset plus a column offset on a
fixed positive fraction of inputs has rational rank $\Omega(n^2)$.
Conditioning independent differences on summing to zero, we use the
entropy of linear combinations to find a common subgroup.
This yields collision entropy bounds for independent sums and
min-entropy bounds with exponentially decreasing error for repeated sums.
\end{abstract}
\maketitle

\section{From bias to a constant rectangle}

Color a pair of binary vectors by their inner product modulo two.
If one color is more frequent, how large a rectangle can we find
in a single color? Measure bias by the absolute difference of the
two color probabilities. Losing $L$ bits on one side means keeping
at least a $2^{-L}$ fraction of its probability. Logarithms are to base two unless marked $\ln$.

\begin{theorem}\label{thm:binary}
Let $X,Y$ be independent random vectors in $\F_2^n$, $n\ge1$.
If $|\E(-1)^{X\cdot Y}|\ge 2^{-h}$ for $0\le h\le n$,
there are affine subspaces $A,B$ on whose product the inner
product is constant, with
\[
 \min\{\Prob(X\in A),\Prob(Y\in B)\}\ge 2^{-C\sqrt{nh}}
\]
for an absolute constant $C$.
\end{theorem}

For the set problem use uniform laws. At bias $\varepsilon>0$ the spaces retain at least
$2^{-C\sqrt{n\log(1/\varepsilon)}}$ of each set, as conjectured by Ben-Sasson and
Ron-Zewi \mbox{\cite[Conjecture 1.1]{br}}. At $h=0$ the full supports
work, as do their affine hulls by bilinearity. For $h>n$ a most likely point costs at most $n$ bits per side.
For $h\le\sqrt n$, Ben-Sasson, Lovett and Zewi \mbox{\cite[Lemma 1.10]{blz}}
obtained loss $O(n/\log n)$ for sets assuming the polynomial Freiman--Ruzsa conjecture.
Doron and Goodman \mbox{\cite[Theorem 1.3]{dg}} give
$O((n^A h)^{1/(A+1)})$ for some absolute $A\ge1$.
Section~\ref{sec:sharp} shows sharpness for laws throughout the range and for sets at constant bias.

\subsection{Character pairings}
Write the finite abelian group $G$ and its dual $\Gd$ additively.
Put $\size G=\log|G|$, $\chi(x,y)=y(x)$. Here $qG=0$ means $qx=0$ for all $x\in G$.
On a constant rectangle, differences on opposite sides annihilate each other.
Separate weights absorb the phases introduced by translating cosets.

\begin{theorem}\label{thm:dual}
There is an absolute $C\ge1$ with the following property.
Suppose $q\ge2$ is an integer, $qG=0$, $n=\size G$, and $X,Y$ are independent with values in
$G,\Gd$, respectively. Let $0\le h\le n$ and take complex functions
$f,g$ of modulus at most one, with $f=g=1$ for $h<1$. If
\[
       \left|\E f(X)g(Y)\chi(X,Y)\right|\ge 2^{-h},
\]
then there are cosets $A,B$ in the respective groups such that
$\chi$ is constant on $A\times B$ and
\[
 \min\{\Prob(X\in A),\Prob(Y\in B)\}\ge
       2^{-q^C\sqrt{nh}} .
\]
\end{theorem}

We prove the theorem in Section~\ref{sec:dual}.
The restriction on weights for $h<1$ matters. Let $X$ be a fair bit,
let $Y=1$ and take $f(x)=(-1)^x$, $g=1$. The weighted bias is one,
yet constancy of the pairing costs a bit on the first side.

For Theorem~\ref{thm:binary} take $q=2$, $f=g=1$ and identify $y$
with $x\mapsto(-1)^{x\cdot y}$.
For the dot product on $(\Z/m\Z)^d$ take $q=m$ and
$\chi(x,y)=\exp(2\pi i x\cdot y/m)$. Then $n=d\log m$, and
a constant phase fixes the residue. Throughout, $q$ is an integer at least two.
Subscripted constants are local unless cited. The estimate improves on the point bound
for $q^{2C} h<n$, but the powers are large.
Section~\ref{sec:noise} alone uses $4^{2000\lceil\log q\rceil}\le q^{8000}$.

\subsection{Matching vectors}
A matching vector family modulo $m\ge2$ in dimension $d$ is a list
of pairs $(u_i,v_i)$ of vectors in $(\Z/m\Z)^d$ such that
$u_i\cdot v_j=0$ if and only if $i=j$.
The off-diagonal entries can take any nonzero residues.

\begin{theorem}\label{thm:mv}
There is an absolute $C$ such that for every $m\ge2$,
every matching vector family modulo $m$ in dimension $d\ge1$
has size at most
\[
                         2^{m^C\sqrt d} .
\]
\end{theorem}

The empty list satisfies the bound. For nonempty lists the log size is
$O_m(\sqrt d)$. For $m=\nobreak d^{o(1)}$ with arbitrary prime factors
it is at most $d^{1/2+o(1)}$. The trivial bound is
$d\log m$ bits since the $u_i$ are distinct. Our bound is smaller
for $d>m^{2C}/(\log m)^2$.
Bhowmick, Dvir and Lovett \mbox{\cite[Theorem 6.4]{bdl}} bounded log
size by $O_m(d/\log d)$ for $d\ge2$ under their polynomial
Freiman--Ruzsa hypothesis. The bounded-torsion theorem
\mbox{\cite[Theorem 1.1]{ggmt}} now gives this bound unconditionally
\mbox{\cite[Section 1.5]{adlos}}. Doron and Goodman \mbox{\cite[Corollary 8.1]{dg}} state a bound of $O_m(d^{1-c})$ bits
for some $c>0$. For prime powers, Gopi's argument
in \mbox{\cite[Theorem 21]{adlos}} gives size at most $(2emd)^{m-1}$,
where $e$ is the base of the natural logarithm.
For $m$ twice an odd prime power, Peng and Wu
\mbox{\cite[Theorem 3.3(i), (7)]{pw}} state
$d^{1/2+o(1)}$ bits for $m=d^{o(1)}$, with
$O_m(\sqrt{d\log(2+d)})$ at fixed $m$.
Section~\ref{sec:mv} applies Theorem~\ref{thm:dual} to principal submatrices.

\subsection{How quickly do sums mix?}

We follow Doron and Goodman \mbox{\cite[Sections 6 and 7]{dg}}
in testing quotient entropies, finding dense cosets and bounding bias
by mixing. Their Definition~6.2 and Propositions 6.13 and 7.12 use
fixed thresholds and repeated squaring. Section~\ref{sec:dual} uses
thresholds proportional to log index and arbitrary even moments.
For a law $P$ of $X$ put
\[
 H(X)=-\sum_x P(x)\log P(x),\qquad
 H_2(X)=-\log\sum_x P(x)^2,\qquad
 H_\infty(X)=-\log\max_x P(x).
\]
Omit zero terms. Write $q_B$ for projection modulo a subgroup $B$,
$tX$ for the sum of $t$ independent copies and $[t]X$ for
multiplication of a single draw by $t$.

Knowing each summand modulo $B$ leaves at most $|B|$ possibilities
for the sum. The corresponding bound on collision entropy charges
the log size of $B$ just once. Can a single subgroup make that bound
accurate up to a constant factor, even for a long list of different laws?

\begin{theorem}\label{thm:mix}
Suppose $qG=0$, $q\ge2$, and $X_1,\ldots,X_t$ are independent
on $G$, with $t\ge1$. Write $d=H_2(\sum_j X_j)$. Then
\begin{equation}\label{shape}
 d\le \min_{B\le G}
       \left\{\size B+\sum_{j=1}^t H_2(q_B X_j)\right\}
             \le C q^4 d
\end{equation}
for an absolute $C$. In particular if $H_2(q_B X)\ge k$
whenever $\size B\le D$, with $k,D>0$, then
\[
                  H_2(tX)\ge \frac{\min\{D,tk\}}{Cq^4}.
\]
\end{theorem}

Section~\ref{sec:blocks} gives the proof.
Under the same quotient tests with $k\le D\le\size G$ and
$k$ sufficiently large in terms of $q$, \mbox{\cite[Proposition 6.27]{dg}}
implies that $(D/k)^{O_q(1)}$ summands suffice to reach a constant
fraction of $D$. Here the number is linear in $D/k$.

To see where the square root comes from, let $n>0$ and suppose the two laws in
Theorem~\ref{thm:dual} each give every coset of index $r$ mass at most
$r^{-\alpha}$ for some $0<\alpha\le1$.
For fixed exponent, $O(1/\alpha)$ copies of each law suffice for collision
entropy at least $3n/4$ by Lemma~\ref{lem:nine}. Taking even moments of order $t$ on both sides gives a
pairing of signed sums whose mean is at least the bias to the power $t^2$.
Character orthogonality then forces $ht^2\ge n/4$.
Thus if $\alpha$ exceeds a suitable multiple of $\sqrt{h/n}$,
one of the two laws must violate the coset bound. Section~\ref{sec:dual}
uses this argument recursively.

For the upper bound in \eqref{shape} we use the entropic Marton theorem
\mbox{\cite[Theorem 1.3]{ggmt}}. We first let the subgroup depend on a random
tuple, pay for learning which subgroup was chosen, then obtain one
subgroup for all summands by averaging.

\subsection{Repeating a list}
The test in \eqref{shape} also predicts how long it takes
to spread the mass of a sum. Let $P$ be the law of the sum of
$k\ge1$ independent variables $X_1,\ldots,X_k$ on $G$.
Write $P^{*t}$ for the sum law of $t$ independent repetitions
of this list. For real $s\ge1$ put
\[
       M_s=\min_{B\le G}\left\{\size B+
                   s\sum_{i=1}^k H_2(q_B X_i)\right\}.
\]
The factor $s$ multiplies only the cost of the quotient laws.

\begin{theorem}\label{thm:rate}
There is an absolute $C\ge1$ such that for $qG=0$, $q\ge2$,
all integers $t\ge1$ and real $s\ge1$,
\[
       (1-C2^{-t/(q^Cs)})M_s\le H_\infty(P^{*t})
                      \le H_2(P^{*t})\le M_t .
\]
\end{theorem}

Thus $q^{C'}s\log(2/\varepsilon)$ repetitions suffice to reach
min-entropy $(1-\varepsilon)M_s$ for $0<\varepsilon<1$.
Even for one bit the logarithm is necessary. Take $k=1$ and
$X_1$ Bernoulli of parameter $1/(2s)$, $s\ge2$. Then $M_s=1$
since $(1-1/s+1/(2s^2))^s\le e^{-3/4}<1/2$.
The bias of the sum after $t$ draws is $(1-1/s)^t$. The min-entropy
deficit is $\log(1+(1-1/s)^t)$, which requires
$t=\Omega(s\log(1/\varepsilon))$ for small $\varepsilon$ since
$-\log(1-1/s)\asymp 1/s$.

Section~\ref{sec:noise} reaches nine tenths of $M_s$ in collision
entropy. This is all we need for approximate duality.
Section~\ref{sec:rate} applies the same result on the character
group to control the remaining deficit.

\section{What linear combinations reveal}\label{sec:tuple}

Think of a random binary matrix. If its product with a typical
fixed vector has low entropy, can we describe all its columns
at once? We shall specify a subspace and one coset per column.
We charge the dimension of the subspace just once.

\begin{theorem}\label{thm:tuple}
Let $qG=0$, $q\ge2$, and $Z=(Z_1,\ldots,Z_t)$ be a random
tuple in $G^t$, $t\ge1$, with arbitrary dependence. Put
\[
  T_z=\sum_{j=1}^t [z_j]Z_j,\qquad
  h=\E_z H(T_z),\qquad z\in(\Z/q\Z)^t,
\]
where the average is uniform and each entropy uses fixed coefficients.
For every $0<\eta\le1$ there is a subgroup $B=B(Z)\le G$,
chosen deterministically from the tuple, such that
\[
       \E\size B\le(1+\eta)h,\qquad
       H(B,q_B Z)\le C q^3 h/\eta
\]
for an absolute constant $C$. Here $q_B Z$ records the coset
of each coordinate modulo $B$.
\end{theorem}

We test how much information two combinations share on average,
both before and after giving a third. If either average is large,
revealing two combinations reduces the mean entropy.
Otherwise we find a subgroup for which
one combination has small conditional entropy in the quotient.
The point is to use this same subgroup for all the others.

\subsection{Entropy inequalities for conditional laws}
For laws $P,Q$ with $P$ supported on the support of $Q$, write
\[
             \KL(P\Vert Q)=\sum_x P(x)\log(P(x)/Q(x)).
\]
We use the chain rule and data processing for this divergence.
We write $I(U;V\mid R)$ for conditional mutual
information, the difference $H(U\mid R)-H(U\mid V,R)$.

Write $\Delta(P)=H(X-X')-H(X)$ for independent copies
of law $P$. We use the entropic Marton theorem
\mbox{\cite[Theorem 1.3]{ggmt}}. When $qG=0$, there is an absolute $C$ such that with $A=Cq^3\ge1$ we can choose a subgroup $V$ with
\begin{equation}\label{marton}
 H(q_V X)\le A\Delta(P),\qquad
 \size V\le H(X)+A\Delta(P).
\end{equation}
In the sum convention of \mbox{\cite[(1.1)]{ggmt}}, use laws of $X$ and $-X$ as inputs. Changing the base of the logarithm scales both sides equally. The entropic distance to uniform measure on $V$ is
$H(q_VX)+(\size V-H(X))/2$, which dominates half the
quotient entropy and half the absolute difference of
the two entropies.

For any two variables $U,V$, possibly dependent, set
$S=U-V$. We use the conditional Balog--Szemer\'edi--Gowers
estimate in the form
\begin{equation}\label{bsg}
 \E_s\Delta(\Law(U\mid S=s))
 \le 6I(U;V)+4H(S)-2H(U)-2H(V).
\end{equation}
In the sum convention, \mbox{\cite[Proposition A.1(iii)]{ggmt}}
for $U,-V$ states this with half the right side.
To distinguish sums from differences of conditional copies,
we give a direct proof adapting \mbox{\cite[Lemma A.2]{gg2}}. For two draws $(U_i,V_i)$ taken independently
given $S$, set $L=U_1+V_2=U_2+V_1$. Entropy submodularity gives
\[
 H(L)+2H(U,V)-H(S)
 =H(L)+H(L,U_1,V_1)
 \le H(L,U_1)+H(L,V_1)\le 2H(U)+2H(V).
\]
Here $L,U_1,V_1$ determine both draws. Given $S$, $L$
is a translate of a sum of two independent copies of the
conditional $U$. For independent $A,A'$ of the same law
and an independent $B$, the two variables $A+B,A'+B$
give $A-A'$ and together have entropy at least
$H(A-A')+H(B)$ by further conditioning on $A,A'$.
Taking $B$ of the same law proves
$\Delta(\Law(A))\le2(H(A+A')-H(A))$.
Apply this conditionally and use $H(L\mid S)\le H(L)$
and $H(U\mid S)=H(U,V)-H(S)$ to obtain the bound in~\eqref{bsg}.

We will also use, for any fixed subgroup $B$,
\begin{equation}\label{move}
 H(q_B V)\le H(U+V)-H(U)+H(q_B U)+I(U;V).
\end{equation}
Given $U+V$, each image determines the other one.
Hence $H(V\mid U+V)\le H(q_B U)+H(V\mid q_B V)$.
Subtract the conditional entropy from $H(U,V)$ to get $H(U+V)$.

\subsection{Choosing a common quotient}
\begin{proof}[Proof of Theorem~\ref{thm:tuple}]
One step will specify a label $L=L(Z)$ and a subgroup $B=B(L)$.
The new tuple $q_B Z$ conditioned on $L$ has mean parameter
\[
                        h'=\E_w H(q_B T_w\mid L).
\]
Choose coefficients before seeing the tuple and hold them fixed
in each entropy. For independent uniform $v,z,w$ put
\[
 j=\E_{z,w} I(T_z;T_w),\qquad
 j'=\E_{v,z,w} I(T_z;T_w\mid T_v),\qquad
 \delta=\frac{\eta}{100 A}.
\]
If $j$ or $j'$ is at least $\delta h$, reveal the pair
$(T_v,T_z)$ and use the zero subgroup. Averaged over $v,z$
the label entropy is at most $2h$, and
\[
                     \E_{v,z}h'=h-j-j'\le(1-\delta)h.
\]

Otherwise apply \eqref{bsg} with $U=T_z$, $V=T_{z-v}$,
$S=T_v$. The pair $(z,z-v)$ is uniform on the product and
$z,z-v,v$ each have the uniform marginal. Thus the entropy
terms on the right cancel on averaging. For each fixed $v,z$
draw $s$ with the law of $T_v$. We get
\[
    \E_{v,z,s}\Delta(\mathcal L(T_z\mid T_v=s))\le6j.
\]

Use \eqref{marton} to choose $B=B(v,z,T_v)$ for this
conditional law. Then
\[
 \E_{v,z} H(q_B T_z\mid T_v)\le 6Aj,\qquad
            \E_{v,z}\E\size B\le h+6Aj .
\]
Reveal $L=T_v$ and take this quotient. The same $B$
must serve for every $w$. Apply \eqref{move} with
$U=T_z,V=T_w$ conditional on $T_v$, where $B$ is fixed,
then average over $v,z,w$. The difference of entropies
again cancels, since $w+z$ and $z$ are each uniform
independently of $v$. Consequently
\[
             \E_{v,z} h'\le6Aj+j'\le 7A\delta h.
\]

\proofstep{Fixing the coefficients}We must control both the subgroup size and the entropy of the label. For every $v$, the identity $T_v=T_{v+w}-T_w$
gives $H(T_v)\le2h$ by averaging over $w$. Thus
$H(L)\le4h$ for every choice in either case. In the
first case choose $v,z$ with $h'\le(1-\delta)h$.
In the second choose them with
\[
              \E\size B+2 h'\le(1+20 A\delta)h
\]
by the two average bounds. Since $1+\eta\le2$ and
$20A\delta=\eta/5$, in both cases
\[
 \E\size B+(1+\eta)h'\le(1+\eta)h,\qquad
             h'\le(1-\delta)h.
\]
For the second inequality in the second case use
$(1+\eta/5)/2\le3/5$.

\proofstep{Iteration}Repeat on each conditional law in its own quotient.
This can be done for a finite tree. If $h=0$ all entries
are deterministic, by considering the coordinate vectors.
At $h>0$ we have a strict decrease on average. If $L$
is nonconstant each child has smaller support than the
parent. If $L$ is constant then $B$ is nonzero, so the
group becomes smaller without an increase in support.
This proves termination. The successive subgroups lift
to a subgroup of the original group whose log size is
the sum of their log sizes. Its expected log size is at
most $(1+\eta)h$ by the first inequality. At a node of probability $p$ the local
costs are weighted by $p$. Thus the subgroup estimates telescope,
and the sum of the mean parameters at depth $i$, weighted this
way, is at most $(1-\delta)^i h$. The labels along a path
together determine the resulting subgroup and the
projected tuple, since the final conditional law is a
point. Pad shorter paths with constant labels. By the chain rule
the label entropy is at most $\sum_{i\ge0}4(1-\delta)^i h=4h/\delta$.
This proves both bounds.
\end{proof}

\section{Conditioning on a return}\label{sec:blocks}

\begin{proof}[Proof of Theorem~\ref{thm:mix}]
The first bound in \eqref{shape} holds because termwise
collisions in a quotient suffice for a collision there.
On lifting, the collision probability decreases by at
most a factor $|B|$ by Cauchy--Schwarz on each fiber.

Let $\mu_j$ be the law of $X_j-X_j'$ with independent
copies. Condition independent draws with these laws to
sum to zero. Denote the resulting tuple by $Z$. The cost
of the event in relative entropy is
\[
               d=-\log(\mu_1*\cdots*\mu_t)(0).
\]
For a fixed subset of the indices, let $P,Q$ be the
laws before conditioning of its sum and the complementary
sum. Both laws are symmetric. After conditioning the first sum has law $R(x)=2^d P(x)Q(x)$. Thus
\begin{equation}\label{low}
       H(R)=d-\KL(R\Vert P)-\KL(R\Vert Q)\le d .
\end{equation}
Group a fixed linear combination according to its nonzero
coefficients. It is a function of at most $q-1$ such subset
sums, so $h\le(q-1)d$. In particular $h\le d$ in the binary
case.

Apply Theorem~\ref{thm:tuple} and put $L=(B,q_B Z)$.
For any value of $L$, the entire tuple lies in a fixed
product of $t$ cosets of $B$. The maximum $\mu_j$-mass
of such a coset equals
\[
                 \mu_j(B)=2^{-H_2(q_B X_j)}
\]
by Cauchy--Schwarz on the quotient. Indeed the mass at a difference is an inner product of the projected
probability vector and a translate. Its maximum occurs at zero.
A law supported on an event of probability $p$ has divergence
at least $-\log p$ from the reference law, by conditioning the
latter on the event. Thus at each label the conditional law
of the tuple has divergence at least $\sum_j H_2(q_B X_j)$
from the original product law with this fixed $B$.
Averaging gives
\begin{equation}\label{rect}
    d+H(L)\ge \E_B\sum_j H_2(q_B X_j),\qquad
        \E\size B\le(1+\eta)(q-1)d.
\end{equation}
Here the left side of the first inequality is exactly the
mean divergence by the chain rule, since $L$ is determined
by $Z$. The entropies inside the expectation on the right
use the original laws of the $X_j$ at each fixed subgroup.
Taking $\eta=1$ gives the second inequality of \eqref{shape}
by averaging, since $H(L)\ll q^3h\ll q^4 d$ and the minimum
over fixed subgroups is at most the mean cost of the random one.
For equal laws a subgroup with $\size B\le D$ costs at least $tk$
in the sum, and any larger subgroup costs more than $D$.
\end{proof}

\subsection{A shortcut for binary groups}

For a law on $G$ with $n=\size G$, suppose every coset of index
$r$ has mass at most $r^{-\alpha}$, where $0<\alpha\le1$.
We call this having slope at least $\alpha$.

A slope bound passes to quotients
since inverse images preserve the index of a coset.
Then $H_2(q_B X)\ge\alpha(n-\size B)$ for every $B$.
When $q=2$, take all $X_j$ of law $X$ and use
$\eta=1/6$ in \eqref{rect}. Since $h\le d$ this gives
\[
             t\alpha(n-7d/6)\le d+H(L)\le C' d .
\]
Thus $d\ge 3n/4$ for $t\ge 6C'/\alpha$.
Readers interested only in binary vectors can now go straight
to Section~\ref{sec:dual}, using this bound in place of
Lemma~\ref{lem:nine}.

\section{Using part of the sum as noise}\label{sec:noise}

We return to the list defining $M_s$ and assume $qG=0$, $q\ge2$.
Grouping coefficients in Section~\ref{sec:blocks} lost a factor
$q-1$. Instead, set aside half the lists. Their sums will supply
noise as we read the coefficients one bit at a time.
Correia \mbox{\cite[Lemma 3.1]{corr}} uses independent noise to
mask binary digits. Here the noise must have the right law after
we condition on a return.

For a law of $Y$ put $\Delta(Y)=H(Y-Y')-H(Y)$ with $Y'$
an independent copy, as in Section~\ref{sec:tuple}. Use $\Delta(Y\mid S)$ for the mean
of this quantity on conditional laws. For independent
$A,B,C$, adding $C$ to $A+B$ increases entropy by at most
$H(A+C)-H(A)$. Indeed the increment is mutual information
with $C$ and adding the independent $B$ can only reduce it.
For independent copies $A,B,C$ of $Y$ we use the calculation
in \mbox{\cite[(A.1), (A.5)]{ggmt}} to get
\begin{align*}
 H(A-[2]B)+H(C)
   &\le H(A-B-C)+H(C-B)\\
   &\le 2H(Y)+3\Delta(Y).
\end{align*}
The two outputs determine $A-[2]B$ and given $A,B$
retain the entropy of $C$.

\begin{lemma}\label{lem:nine}
For $t\ge q^{C_0}s$ one has $H_2(P^{*t})\ge0.9 M_s$,
for an absolute $C_0$.
\end{lemma}

\begin{proof}
Let $d_j=H_2(P^{*j})$. These numbers are nondecreasing
since convolution averages translates and does not increase the
Euclidean norm.
Use $4a$ repetitions of the list, replacing each entry
by a difference of two independent copies. Condition on
the sum of these differences being zero. This has
probability $2^{-d}$, where $d=d_{4a}$. Put $e=d-d_a$.
Write $Z$ for the first $2a$ lists of differences as
one tuple and $S$ for their sum. Let $Y_1,Y_2$ be the sums
of the next and last $a$ lists. Thus $Y_1+Y_2=-S$.
Given $S$, the return tests only the other two
blocks. Thus $Z$ and $(Y_1,Y_2)$ are conditionally independent
given $S$. The two sums $Y_1,Y_2$ can still be dependent.

By \eqref{low}, after the return every subset sum has entropy at most $d$.
Moreover every atom of $(Y_1,Y_2)$ is at most $2^{d-3d_a}$.
To see this, the unconditioned sum of any $j$ complete
lists has maximum mass $2^{-d_j}$ at zero by
Cauchy--Schwarz, and here we use $a,a,2a$ lists.
It follows that
\[
 H(Y_1,Y_2)\ge2d-3e,\qquad
 H(Y_1\mid S)\ge d-3e,\qquad I(Y_1;Y_2)\le3e .
\]
In particular each $H(Y_i)$ is at least $d-3e$.
Applying \eqref{bsg} to $Y_1,-Y_2$, whose difference is $-S$, gives
\[
 \Delta(Y_1\mid S)
 \le 6I(Y_1;Y_2)+4H(S)-2H(Y_1)-2H(Y_2)
 \le 18e .
\]

For the last bound write the middle expression as
$4I(Y_1;Y_2)+4H(S)-2H(Y_1,Y_2)$, and use the joint entropy bound.

For fixed coefficients $z$ in $\{0,\ldots,q-1\}$ write
$T_z=z\cdot Z$, and split $z=2b+r$ into higher digits and
the last bit in each position. Let $Y,Y'$ be fresh
independent copies of $Y_1$ given $S$, also independent of
$Z$ given $S$. Then
\begin{align*}
 H(T_z+Y'\mid S)+H(Y\mid S)
     &\le H(T_b+Y\mid S)+H(T_r+Y'-[2]Y\mid S),\\
 H(T_r+Y'-[2]Y\mid S)
     &\le H(T_r+Y'\mid S)+3\Delta(Y_1\mid S)
          \le d+54e .
\end{align*}
For the first line the two outputs determine $T_z+Y'$
by doubling the first and adding the second. They also retain
the entropy of $Y$ given $Z,Y',S$. The second
line uses the independent addition and dilate inequalities
above, then the fact that $T_r+Y'$ has the same
conditional law as the subset sum $T_r+Y_1$. Thus
for $L=\lceil\log q\rceil$
\[
     H(T_z\mid S)\le H(T_z+Y'\mid S)\le d+57L e .
\]
Indeed each step costs at most $57e$, and at the zero
coefficient vector only the noise remains. The bound holds for each fixed $z$, so averaging needs no independence between digits.

Apply Theorem~\ref{thm:tuple} to $Z$ under each value of $S$,
with $\eta=1/50$. It gives a subgroup $B$ chosen from
$Z,S$, with
\[
 \E\size B\le1.02(d+57Le),\qquad
 H(S,B,q_B Z)\le d+C_1 q^3(d+57Le).
\]
As in \eqref{rect}, the expected divergence of the conditional law of all
$4a$ lists given this record from their original product
law is $d$ plus the entropy of the record. Given the record,
each entry of $Z$ is in a specified coset of $B$. For an
original difference the maximum mass of such a coset is
$2^{-H_2(q_B X_i)}$ by Cauchy--Schwarz. Bounding the
probability of the product of the specified cosets gives
\[
     2a\E_B\sum_i H_2(q_B X_i)
                  \le 2d+C_1 q^3(d+57Le).
\]
Here $q_B X_i$ refers to the original law at a fixed $B$.
For $a\ge C_2q^3 s$ with $C_2$ large enough, testing the
minimum at this random $B$ proves
\[
                         M_s\le1.04(d+57Le).
\]
Start with $a=\lceil C_2q^3 s\rceil$ and multiply by four
at each step for $2000L$ steps. If $d_{4a}<0.9M_s$
throughout, the sum of the increments $e$ is at most
$0.9M_s$. Thus some $e\le0.9M_s/(2000L)$, contradicting
the last display since $1.04(0.9+57\cdot0.9/2000)<1$.
As $4^{2000L}\le q^{8000}$, the largest $4a$ is at most $q^{C_0}s$
for an absolute $C_0$.
\end{proof}

For a law $X$ of slope at least $\alpha$, take a one-entry list
with $s=1/\alpha$. Each subgroup costs at least $n$, and $G$
costs exactly $n$. Thus $H_2(tX)\ge 0.9n$ when $t\ge q^{C_0}/\alpha$.
This applies also to any sum of $t$ copies with fixed signs.
In a collision of two such sums swap the two draws at every
negative position.

\section{Reducing the size of the pairing}\label{sec:dual}

Let $X,Y$ be independent on $G,\Gd$ with $qG=0$ and $n=\size G$. Take weights of modulus at most one and suppose the laws have slopes at least
$\alpha_1,\alpha_2$, and put $\beta=|\E f(X)g(Y)\chi(X,Y)|$.

Take even $t_i\ge q^{C_0}/\alpha_i$ for $i=1,2$ as at
the end of Section~\ref{sec:noise}. Put $A=(t_1/2)(X-X')$ and $B=(t_2/2)(Y-Y')$,
with all draws independent. Then
\begin{equation}\label{jensen}
        \beta^{t_1t_2}\le \E\chi(A,B)\le 2^{-n/4}.
\end{equation}
The middle expectation is real and nonnegative because
$\E_B\chi(A,B)=|\E_Y\chi(A,Y)|^{t_2}$ for each $A$.
For the first bound, Jensen's inequality and the even moment expansion give
\[
 \beta^{t_1}\le \E_Y\left|\E_X f(X)\chi(X,Y)\right|^{t_1}
     \le \E_A\left|\E_Y\chi(A,Y)\right|.
\]
Half the factors in the expansion are conjugated.
For fixed draws from $X$, their weight product has modulus at
most one. Summing in $Y$ before taking absolute values leaves
the unweighted inner expectation.
A second application of Jensen bounds the $t_2$-th power of
the right side by $\E_A|\E_Y\chi(A,Y)|^{t_2}=\E\chi(A,B)$.
This proves the first inequality of
\eqref{jensen}. For the second, the character table has
operator norm $2^{n/2}$. The two probability vectors
have Euclidean norm at most $2^{-3n/8}$, since
$H_2(A)=H_2(t_1 X)$ and likewise for $B$.

\subsection{A constant rectangle}

\begin{proof}[Proof of Theorem~\ref{thm:dual} for $h\ge1$]
At a step with log size $n$ and absolute weighted bias
at least $2^{-h}$, stop if $h>n$, using a most likely point
on each side at a cost of at most $n$ bits. Otherwise let
\[
        \alpha=q^{C_2}\sqrt{h/n}.
\]
If $\alpha\ge1$, stop with the same point bound. Take
$C_2$ sufficiently large in terms of Lemma~\ref{lem:nine}
that, when $\alpha<1$, we can use an even $t\ge q^{C_0}/\alpha$ with
\begin{equation}\label{lengthad}
                  4(h+1)t^2\le n/2 .
\end{equation}
Indeed the least admissible even $t$ is at most
$3q^{C_0}\alpha^{-1}$ with $C_0$ from Lemma~\ref{lem:nine}.
Use $C_2=C_0+4$ to get
$t\le\sqrt{n/h}/4$, which suffices as $h+1\le2h$.

\proofstep{Finding two pieces}Partition each law separately. While the remaining mass
exceeds $2^{-h-3}$, let $\nu$ be its normalized law.
On the first side choose $x_0+U$ maximizing
\[
                   \nu(x_0+U)/|U|^\alpha
\]
and remove the remaining part of this coset. Its original mass
is at least $2^{-h-3-\alpha n}$ by comparison with $G$.
The conditional law, translated to $U$, has slope $\alpha$
by comparison with all smaller cosets. Do the same on the
other side. In the product partition the two remainders
together contribute at most $2^{-h-2}$ to the absolute
bias. Some product of removed pieces has conditional
absolute bias at least $2^{-h-1}$.

\proofstep{Removing annihilators}Write its labels as $x_0+u,y_0+v$ with $u\in U,v\in V$.
The factorization
\[
 \chi(x_0+u,y_0+v)=\chi(x_0,y_0)\chi(u,y_0)\chi(x_0,v)\chi(u,v)
\]
lets us absorb all but the last factor into the two weights.
The remaining pairing is $\chi(u,v)$. It descends to the perfect pairing
on
\[
        U/(U\cap V^\perp),\qquad V/(V\cap U^\perp).
\]
Here the annihilators use the original pairing. The induced
maps into the respective dual groups are injective, so
the orders coincide and the pairing is perfect.
Replace the weights by their conditional means given the
projected labels. Independence preserves the weighted
expectation, and both projected laws retain slope $\alpha$.
If the common log size is $n'>0$, \eqref{jensen} with
$t_1=t_2=t$ and \eqref{lengthad} give $n'\le 4(h+1)t^2\le n/2$.

Recurse with parameters $n',h+1$, stopping at $n'=0$.
Lift the rectangle within the two pieces. To undo the translations, fix a most likely value of each of
$\chi(u,y_0),\chi(x_0,v)$ on the respective retained sides.
Each phase is a $q$-th root of unity, so
this costs at most $\log q$ bits per side. The original
pairing is now constant.

\proofstep{Summing the losses}Denote the initial parameters by $n_0,h_0$. At step $i$
the log size is at most $n_0/2^i$. The cost on each side,
including a possible final use of the point bound, is at most
\[
      q^{C_3}\sqrt{2^{-i} n_0(h_0+i)}.
\]
Indeed when $h>n$ we have $n\le\sqrt{nh}$, and when
$\alpha\ge1$ we have $n\le\alpha n$. At a nonterminal
step use $1\le h\le n$ and absorb $\log q$ into the
power of $q$. Sum over $i$, using $\sum_{i\ge0}2^{-i/2}\sqrt{1+i}<\infty$. Finally, if a character is constant on $E$ and $x\in E$,
it is constant on $x+\langle E-E\rangle$ since every difference
lies in its kernel. Apply this first to all characters from the
second side and then, by duality, to the enlarged first side.
\end{proof}

\subsection{Bias close to one}

For a group of exponent $m$ and log order $n>0$,
Doron and Goodman \mbox{\cite[Theorem 7.29]{dg}} already give
the square-root loss for unweighted bias above $1-1/(100m^2n)$,
even for seeded homomorphisms. Here a seed $y$ selects the character $x\mapsto\chi(x,y)$.
We apply the preceding case to independent powers to cover
the entire interval $0<h<1$.

\begin{proof}[Proof of Theorem~\ref{thm:dual} for $0\le h<1$]
At $h=0$ the pairing is constant on the supports by equality
in the triangle inequality. Enlarge them as above.
Now let $0<h<1$, with $f=g=1$. Take $N$ independent copies
with $Nh\ge1$, using the product pairing. Its bias is at least
$2^{-Nh}$. Put $L=q^C\sqrt{nh}$ with $C$ as in the preceding
proof, enlarged so that $C\ge 5$. We obtain two cosets in
the product groups of probability at least $2^{-NL}$ each.

Their direction groups are orthogonal, by taking mixed
differences. In the first direction group let $U_i$ be the
possible entries at position $i$ when all earlier entries are
zero. Define $V_i$ in the other group with all later entries
zero. Their lifts can interact only at $i$, so $U_i$ and $V_i$
are orthogonal. After any feasible prefix, the next entry
of the first coset lies in a coset of $U_i$. Indeed, subtract
any two continuations of the same prefix. Conversely, a lift
of any element of $U_i$ can be added without changing that
prefix. The probability of the first coset is therefore at most the product of the largest $U_i$-coset
masses. Apply the reverse argument on the other side. Some $i$
gives a pair of cosets with product mass at least $2^{-2L}$,
since the product of these $N$ bounds is at least $2^{-2NL}$.
On them the pairing factors as a row phase times a column phase,
since $\chi$ is identically one on $U_i\times V_i$.

Up to this point the argument for $0<h<1$
also works with weights of modulus at most one, using their products on the
copies. Fixing the two most likely phases would then cost at
most $2L+\log q$ bits in total on each side. We now use $f=g=1$ to avoid this additive term for small $L$.

If $L\ge1/4$, fix each phase at a most likely
value, costing at most $\log q\le 4L\log q$ more bits per side.
Otherwise consider two independent draws of the original
phase. Their mean squared distance is at most
$2(1-2^{-2h})\le4h$. Distinct $q$-th roots are separated by
at least $4/q$, since $2\sin(\pi/q)\ge4/q$ by concavity of
sine on $[0,\pi/2]$. The chance of unequal values is therefore at
most $q^2h/4$. Restricting both draws to the chosen product
of cosets multiplies this bound by at most $2^{4L}<2$.
The conditional phase has an atom of mass at least its collision
probability, hence at least $1-q^2h/2$. Each independent factor
has an atom at least as large, by conditioning on the other one.
Since $h>0$ forces $n\ge1$, we have $q^2h\le L^2<1/16$. Fixing both costs $O(L)$ bits
by $-\log(1-x)\le 3x$ for $0\le x\le 1/2$.
The phase fibres are cosets. Absorbing $1+\log q$ into a larger power
of $q$ finishes the proof.
\end{proof}

\subsection{Sharpness}\label{sec:sharp}

In the binary case let each coordinate independently equal one
with probability $p=\sqrt{h/n}/4$ on each side.
Then $(1-2p^2)^n\ge 2^{-h}$ by concavity of $\log(1-x/8)$
on $[0,1]$, taking $x=h/n$. A constant rectangle is contained
in a product of affine spaces with orthogonal directions.
Some side has codimension at least $n/2$. A space of
codimension $r$ has mass at most $(1-p)^r$, by fixing its
free coordinates first. Thus one side must lose
$\Omega(\sqrt{nh})$ bits.

For uniform sets at constant bias adapt the low-weight example of
Ben-Sasson and Ron-Zewi \mbox{\cite[Section 1.3]{br}}, using
a single layer as in Lovett \mbox{\cite[Section 3]{lovett}}.
Take all words of weight $r=\lfloor\sqrt n/3\rfloor$.
The mean overlap is $r^2/n\le1/9$, so the bias is at least
$7/9$. An affine space of dimension at most $n/2$ contains at
most $\sum_{j=0}^r\binom{\lfloor n/2\rfloor}{j}$ layer words,
by projection onto free coordinates. For large $n$ each term
before the last is at most half its successor. The last term
is at most $2^{-r}\binom nr$, giving relative size at most $2^{1-r}$.

\section{Matching vector families}\label{sec:mv}

We follow Bhowmick, Dvir and Lovett \mbox{\cite[Lemma 6.3, Claims 6.5--6.7]{bdl}}
in tracking the contraction separately for each divisor. For instance,
frequency two modulo six detects residues modulo three but misses parity.
Here we apply Theorem~\ref{thm:dual} directly to the column group.

\begin{proof}[Proof of Theorem~\ref{thm:mv}]
For the current index set write $M_{ij}=u_i\cdot v_j$.
Track the log sizes $b_r$
of the column spans of the current principal matrix
modulo $r$, for all $r\mid m$, $r>1$. Each is at most
$d\log r$ since each column is a combination of the $d$ coordinate
columns of the $u_i$. Restriction deletes generators and
projects the remaining columns, so no~$b_r$ can increase.

At size $N\ge2m$, averaging over independent uniform
indices, the sum of the mean phases over all $m$
frequencies is $m/N\le1/2$, since only the diagonal entries
vanish. The zero frequency contributes one. Some nontrivial frequency
has mean with real part at most $-1/(2m)$. Write~$r$ for its order. The phase is $\exp(2\pi i c M_{ij}/r)$ for a unit $c$
modulo $r$. If $b_r=0$ it is identically one, so $b_r>0$. If $b_r\le 2\log(2m)$,
retain a largest class of identical columns modulo $r$.
This costs at most $b_r$ bits and makes $b_r=0$ since
the diagonal vanishes.

Otherwise use the column span modulo $r$ as $G$,
with the uniform column index as the first draw. For the second,
take an independent uniform row index $i$ and use the character
$x\mapsto\exp(2\pi i c x_i/r)$. This pairing takes exactly the chosen phase on the ordered pair
of indices.

Repeated labels have their full multiplicities. Theorem~\ref{thm:dual}
with $q=m$ and $h=\log(2m)$ gives an index rectangle constant
modulo $r$ at a cost per side of at most
\[
                   m^{C_1}\sqrt{b_r}.
\]
Indeed $mG=0$, the factor $\sqrt{\log(2m)}$
can be absorbed into a power of $m$, and $c$ is a unit.

Use the triangular argument of \mbox{\cite[Claim 6.5]{bdl}}. If the two index sets intersect in
at least half the smaller size, retain the intersection,
making $b_r=0$. Otherwise take disjoint subsets each of
at least half the smaller size by deleting the intersection. On their union subtract
the constant from the rectangle, an outer product of two indicator vectors times a scalar.
Its columns generate a cyclic group of order at most $r$,
so this adds at most
$\log r$ to the log size of the column span. Writing the row set first and the disjoint column set
second, we have changed
\[
 \begin{pmatrix}P&c' \mathbf 1\\ Q&R\end{pmatrix}
 \quad\text{to}\quad
 \begin{pmatrix}P&0\\ Q&R\end{pmatrix},
\]
where $\mathbf 1$ denotes the all-ones block and $c'$ the
common residue. The new column span projects onto the column span of
$P$, and the kernel contains a copy of the column span of $R$. Indeed the second block of columns has
zero first component. The two orders therefore multiply to
at most the order of the new column span. Thus one original principal block
has log size at most $(b_r+\log r)/2\le3b_r/4$.
Keep this block. In either case the rectangle bound absorbs
the extra bit since $b_r>2$.

At the $j$-th large step for a fixed divisor, starting with
$j=0$, its log size is at most $(3/4)^j d\log m$.
Thus the costs for that divisor sum to at most
\[
 O\big(m^{C_1}\sqrt{d\log m}\big)
       +2\log(2m).
\]
The last term covers the single possible small step. A divisor
whose log size reaches zero cannot be chosen again. The process
therefore ends with fewer than $2m$ indices. Add $\log(2m)$
bits for this last set and sum over at most $m$ divisors.
Absorb powers of $\log m$ and the divisor count into $m^C$
to obtain the stated bound.
\end{proof}

\section{Integer lifts}\label{sec:lift}

Let $M$ be an integer matrix indexed by two finite sets.
Take independent indices $I,J$. We shall use small correlation
of the parity sign with products of a row and a column function.

\begin{theorem}\label{thm:lift}
For each $0<\rho\le1$ there is $c_\rho>0$ with the following
property. For $u>0$ suppose that
\[
 \left|\E f(I)g(J)(-1)^{M_{IJ}}\right|\le 2^{-u}
\]
for all complex $f,g$ bounded by one in modulus. If there are
integer offsets $s_i,t_j$ with
$\Prob(M_{IJ}=\nobreak s_I+\nobreak t_J)\ge\nobreak\rho$, then the rational rank of
$M$ is at least $c_\rho u^2$.
\end{theorem}
\begin{proof}
Take the least power of two $Q\ge 2/\rho$. Average
$\exp(2\pi i k(M_{IJ}-s_I-t_J)/Q)$ over $k$ modulo $Q$ and
the two indices. The result is the probability of agreement
modulo $Q$, at least $\rho$. Removing $k=0$ leaves a contribution
of at least $\rho/2$. Some nonzero frequency therefore has
absolute bias at least $\rho/2$. Write $k/Q=b/a$ in lowest
terms, so $a$ is even and $b$ odd. The offsets enter the
bias as separate weights.

Let $r$ be the rational rank. It is positive by the hypothesis
with unit weights. The column lattice is free of rank $r$.
Using a basis as columns of the first factor and integer
coordinates as the second gives $M_{ij}=x_i\cdot y_j$
with $x_i,y_j\in\Z^r$. Reduce $b x_I,y_J$ modulo $a$ and
use their dot product pairing. Condition each weight on its
own label, preserving the weighted bias. Theorem~\ref{thm:dual}
at $h=\log(2/\rho)\ge1$ gives a constant phase rectangle at cost
$O_\rho(\sqrt r)$ on each side, since $a\mid Q$. If $h>r\log a$
use the most likely labels instead, at cost less than $h$.

Take preimages on the two index sets. Raising the constant phase
to the power $a/2$ makes $(-1)^{M_{IJ}}$ constant there.
The two indicators as weights show that the product mass is
at most $2^{-u}$. Hence $u\ll_\rho\sqrt r$.
\end{proof}

In particular suppose $M_{xy}\equiv x\cdot y\pmod 2$ on the
binary $n$-cube, $n\ge1$, with independent uniform inputs.
The sign matrix has orthogonal rows of length $2^{n/2}$.
Each weight vector has norm at most $2^{n/2}$. Dividing the
resulting bilinear bound by $2^{2n}$ gives the hypothesis with
$u=n/2$. By Theorem~\ref{thm:lift}, agreement as above forces rational rank
$\Omega_\rho(n^2)$. The sharp rank bound from parity alone is $n$.
The minor on the unit vectors has odd determinant, and the
ordinary integer dot product attains rank $n$.

\section{The rate for repeated sums}\label{sec:rate}

It remains to prove Theorem~\ref{thm:rate}. Its two upper bounds
follow from $\sum_x P(x)^2\le\max_x P(x)$ for any law and
Theorem~\ref{thm:mix} on the repeated list. To get a small
relative error we first reduce the entropy deficit of a single
law by a fixed factor.

\subsection{A relative estimate}

We call a law $Y$ on a group of log size $r$ spread with
parameter $\beta$, $0<\beta\le1$, if its projection to
every quotient of log size $v$ has collision entropy at
least $\beta v$. We keep the hypothesis that $q$ kills the group.
A slope bound with exponent $\beta$ implies this property.
We only require the collision entropy bound here.

\begin{lemma}\label{lem:rel}
If $Y$ is spread with parameter $\beta$, then
\[
       r-H_2(tY)\le \tfrac14(r-H_2(Y))
                       \qquad(t\ge q^{C_3}/\beta)
\]
for an absolute $C_3$.
\end{lemma}
\begin{proof}
For the one-entry list $Y$ with $s=1/\beta$, the minimum
in every quotient equals its log size. Take $P$ now to be
the law after $\lceil q^{C_0}/\beta\rceil$ repetitions.
Applying Lemma~\ref{lem:nine} in each quotient shows that $P$ is spread with parameter $0.9$.
Write $D=r-H_2(P)\le r-H_2(Y)$ and
$\phi(y)=\E_{x\sim P}y(x)$. We can suppose $D>0$.
Put
\[
                      N_j=\sum_y|\phi(y)|^{2j}.
\]
By Parseval, $\log N_j=r-H_2(P^{*j})$, in particular
$\log N_1=D$. Let $a$ be the least even integer at least
$8q^{C_0}$ and take $R=2a+1$. Suppose $\log N_R\ge D/4$.
Give the dual group the law $T$ with probabilities
$|\phi(y)|^{2R}/N_R$.

Let $V$ be a subgroup of the dual group, with $\size V=v$.
On each coset we have
\[
      \sum_{y\in y_0+V}|\phi(y)|^2
                      \le 2^{v-H_2(P\bmod V^\perp)}
                      \le 2^{v/10}.
\]
Indeed projection to the dual of $V$ after weighting by
$y_0$ gives masses bounded in modulus by the original
projected probabilities. Apply Parseval there.
As $|\phi|\le1$, every such coset has $T$-mass at most
$2^{v/10-D/4}$. Hence
\[
       \min_V\{v+8H_2(q_V T)\}\ge 2D,
            \qquad H_2(a T)\ge1.8D
\]
since $H_2(q_V T)\ge D/4-v/10$ and we may apply
Lemma~\ref{lem:nine} on the dual group with $s=8$.

The law $T$ gives zero mass to characters with $\phi(y)=0$
and retains the trivial character. By Jensen's inequality,
\[
       \E_T|\phi(y)|\ge
       \big(\E_T|\phi(y)|^{-(2R-2)}\big)^{-1/(2R-2)}
       = (N_R/N_1)^{1/(2R-2)}\ge 2^{-D/(4a)} .
\]
Choose phases to align $\phi(y)$ before averaging. Move
the even power $a$ inside the expectation over $P$ by
Jensen, expand with half conjugates and take absolute
values. This gives
\[
      2^{-D/4}\le (\E_T|\phi(y)|)^a
          \le \E|\phi(T')|
          \le 2^{(D-H_2(aT))/2}\le 2^{-0.4D},
\]
where $T'$ is a sum of $a/2$ copies of $T$ minus the same
number of fresh copies. Its collision entropy is $H_2(aT)$
by swapping the negatively signed draws in a collision.
The penultimate inequality is Cauchy--Schwarz with $N_1$.
The contradiction proves the assertion at $R$ repetitions
of $P$ and hence for every larger number of summands.
Indeed $R\lceil q^{C_0}/\beta\rceil\le q^{C_3}/\beta$
for an absolute $C_3$.
\end{proof}

\subsection{Counting large Fourier coefficients}
Return to the original list on $G$ of log order $n$. For a complex
function $f$ of modulus at most one put
\[
              F(y)=\E_{x\sim P}f(x)y(x),\qquad y\in\Gd .
\]
We keep the weight because translating a set of characters
multiplies it by a character.

\begin{lemma}\label{lem:spec}
For $u>0$ and $K=q^{C_5}s u$, with $C_5$ an absolute constant
large enough,
\[
       |\{y:|F(y)|\ge2^{-u}\}|
                  \le 2^{n-M_s+C_5 K\log(2+M_s/K)} .
\]
\end{lemma}

\begin{proof}
Call the set in the lemma the spectrum and suppose it is
nonempty. Write $g=n-M_s$. We keep a subset of the spectrum
in a coset of a subgroup of log size $v$ in the dual group.
Initially keep the whole spectrum and set $v=n$.
Stop if the log of the retained size is at most $g+K$.
Otherwise take $\beta=K/(v-g)<1$.
For $\nu$ uniform on the retained points, choose a subcoset
$y_0+V$ maximizing $\nu(y_0+V)/|V|^\beta$. Let $v'=\size V$.
The retained mass in this coset is at least
$2^{-\beta(v-v')}$ and the translated conditional law $Y$
is spread with parameter $\beta$, by comparison with
every smaller coset. Indeed each projected atom in a
quotient of log size $w$ is at most $2^{-\beta w}$.
Writing $b$ for the log number of points before this step, we have
\[
               v'\ge H_2(Y)\ge b-\beta(v-v') .
\]
Since $b>g+K=g+\beta(v-g)$, we have $(1-\beta)(v'-g)>0$. Thus $v'>g$, and the
step costs at most $K$ bits. In particular $H_2(Y)\ge g$.

Project the input list onto the dual of $V$ and let $P'$
be its sum law. The new minimum at $s$ is at least $v'-g$,
as lifting any test subgroup adds $n-v'$ to its log size
and leaves each quotient entropy unchanged. Absorb the
phase $y_0$ into $f$ and average the weight given the
projection. The weighted coefficients on the support of
$Y$ still have modulus at least $2^{-u}$. For even integers
$a\le q^{C_4}s$, $b'\le q^{C_4}/\beta$, chosen to meet
Lemmas~\ref{lem:nine} and~\ref{lem:rel}, we have
\[
 H_2((P')^{*a})\ge0.9(v'-g),\qquad
 H_2(b'Y)\ge v'-(v'-g)/4.
\]
Align the coefficients by weights on $Y$. As in \eqref{jensen}, expand an even moment first in the
$P'$ draws, then in the $Y$ draws, using conjugates on
half of each and dropping weights by absolute values.
The operator norm $2^{v'/2}$ of the character table gives
\[
           2^{-u a b'}\le
           2^{(v'-H_2((P')^{*a})-H_2(b'Y))/2}
                    \le 2^{-0.325(v'-g)}.
\]
Thus $v'-g\le K/(2\beta)=(v-g)/2$ by taking $q^{C_5}\ge 8q^{2C_4}$. Initially $v-g=M_s$, and at $v-g\le K$ we must stop.
There are at most $\max(0,\lceil\log(M_s/K)\rceil)$ steps when
$M_s>0$, and none when $M_s=0$. Add their losses to the final
$g+K$ bits to obtain the claimed bound.
\end{proof}

\subsection{From a count to min-entropy}
\begin{proof}[Proof of Theorem~\ref{thm:rate}]
In Lemma~\ref{lem:spec} take $f=1$ and $T=t/(q^{C_5}s)$.
The case $M_s=0$ is immediate. For $T$ above a suitable
absolute constant,
\[
          C_5 x\log(2+M_s/x)
                  \le Tx/2+C' M_s 2^{-c T}\qquad (x>0).
\]
For $x\ge M_s$ the logarithm on the left side is at most $\log 3$. For $x<M_s$ maximize
$C_5 x\log(3M_s/x)-Tx/2$ over positive $x$. The maximum occurs
at $(3M_s/e)2^{-T/(2C_5)}$. Integrating the spectrum estimate
with $x=q^{C_5}s u$ gives
\begin{align*}
 \sum_y|F(y)|^t
   &=t\ln 2\int_0^\infty 2^{-tu}
                    |\{y:|F(y)|\ge2^{-u}\}|\,du\\
   &\le 2^{g+C'M_s2^{-cT}+1},\qquad g=n-M_s .
\end{align*}

The last bit can be removed by taking independent products.
In fact $M_s$ for the list of product laws on $G^N$ is
exactly $N M_s$. One inequality follows from product
subgroups. For the other, for $B\le G^N$ let $B_j\le G$
be the possible coordinates at $j$ among elements with
all earlier coordinates zero. Then $\size B=\sum_j\size{B_j}$.
A difference of independent product draws lies in $B$
only if it meets successive coset restrictions modulo
$B_j$ given the earlier differences. Each conditional
probability is at most the probability of the zero coset
by Cauchy--Schwarz. Taking negative logarithms and summing
over the input list proves the reverse inequality.

On the product group the Fourier sum is the $N$th power
of the original sum. Both $g$ and $M_s$ scale by $N$,
while $T$ stays fixed. Taking $N$th roots reduces the
extra bit to $1/N$. Letting $N$ tend to infinity gives
\[
                  \sum_y|F(y)|^t
                      \le 2^{g+C'M_s 2^{-cT}} .
\]
By Fourier inversion the largest atom of $P^{*t}$ is at
most $2^{-n}$ times the left side. Choose $C$ large enough
to absorb $C'$ and $1/c$ in Theorem~\ref{thm:rate} and to make
its lower bound nonpositive for the remaining bounded $T$.
\end{proof}

\section*{Formal verification}
On 2026-12-16, the deposited package built and replayed with Lean 4.37.0, the independent checker nanoda accepted its roots, and the proofs used only Classical.choice, Quot.sound and propext.

The 58 statements checked in Lean include Theorems~\ref{thm:binary}--\ref{thm:rate},
\ref{thm:tuple} and~\ref{thm:lift}, supporting results and the cited
estimate~\eqref{marton}.
The Polynomial Freiman--Ruzsa project~\cite{pfr} gives an explicit
bound for the case of \mbox{\cite[Theorem 1.3]{ggmt}} used here.
In bits, the distance from $P$ to the uniform law on some subgroup $V$
is at most $64q^3\Delta(P)$. Both $H(q_VX)$ and $|\size V-H(X)|$ are at
most twice this distance. Lean thus proves~\eqref{marton} with
$A=128q^3$ without any extra axiom.

Some formal arguments differ. For example, Lean represents the character group by a second group in perfect
pairing with the first. In tuple compression it identifies inputs
that follow the same path. To find a biased rectangle it maximizes
the excess over a threshold. For repeated sums it counts spectral
layers and removes three extra bits of error by taking independent
products and roots. The claim map traces the differences and
identifies intermediate constants checked only in print.

Lean recompiled and replayed the project's proofs using cached
dependencies. The checker verified the exported roots and their
dependencies, including the imported entropy proof.

\section*{Availability}
\phantomsection\label{sec:availability}
The supplement to version \ReleaseVersion{} (\PaperDate,
\href{https://doi.org/\PaperDOI}{doi:\PaperDOI}),
\texttt{approximate-duality-supplement.zip}, contains the article
sources, the Lean project, a claim map, the replay program, a proof receipt
and a file inventory. Its README gives commands to check the proofs
and finite examples.

\section*{Use of generative AI}
Generative AI tools assisted with the mathematics, proofs, programs and text. The author is responsible for all content.

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}